\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}
\renewcommand{\arraystretch}{1.18}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={Exceptional Franel primes for a fixed gravitational orbit},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Exceptional Franel primes]{Exceptional Franel primes for a fixed gravitational orbit}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
For every admissible parameter, the first two digits of a linear combination of three truncated series of level six vanish. The next digit obeys a quadratic lifting law. We express its critical value in terms of a Picard--Fuchs polynomial and use the second derivative of the reduced period to treat the supersingular case separately. A search up to $10^6$ yields five exceptions across two fixed orbits. For a fixed orbit, the criterion requires both the value at the vertex and the displacement from it. Whether infinitely many exceptions occur remains open.
\end{abstract}
\maketitle
\section{Three truncations of a single period}
Let $p>3$ be a prime and let $d\in\Zp$ with $\Delta(d)=d(d-4)(d-36)$ a unit. We call the pair $(p,d)$ admissible. Let $f_n=\sum_{j=0}^n\binom nj^3$, $b\in\mathcal B=\{0,4,36\}$ and
\[
 U_{b,n}=\sum_{j=0}^n\binom nj(1-b/4)^{n-j}f_j,\quad
 a_{b,n}=\binom{2n}n U_{b,n},\qquad
 F_b(d)=\sum_{n=0}^{p-1}\frac{a_{b,n}}{(d-b)^n}.
\]
We use $0^0=1$. In particular $U_{4,n}=f_n$. The letter $b$ identifies the binomial transform. Write
\[
 \lambda=(8,-9,1),\qquad
 T_b(d)=\left(\frac{d(d-b)}p\right)F_b(d),\qquad
 \mathcal C(d)=\sum_{b\in\mathcal B}\lambda_b(d-b)T_b(d).
\]
We evaluate the character by reduction in $\Fp$ and lift it to $\{\pm1\}$. The indices in a triple always follow the order $0,4,36$. We denote the same sum by $\mathcal C_p$ when the prime varies. We say that $p$ is \emph{exceptional for $d$} if $p^3\mid\mathcal C_p(d)$.
\begin{thm}\label{th:main}
The $T_b(d)$ have the same residue $H$ modulo $p$ and $\mathcal C(d)\equiv0\bmod p^2$. Define $k=(T_4-T_0)/p\bmod p$. For $v\in\Zp$,
\begin{equation}\label{eq:lift}
\boxed{\displaystyle
 \frac{\mathcal C(d+pv)}{p^2}\equiv
 \frac{\mathcal C(d)}{p^2}+
 \frac{432k}{d-36}v+
 \frac{432H}{\Delta(d)}v^2\pmod p.}
\end{equation}
If $H=0$, then $T_b(d)\equiv0\bmod p^2$ for all three indices.
\end{thm}
The pairwise comparison by Pineda Montoya and Men\dj{}u\v{s}i\'c \cite{local} uses points with complex multiplication. Their intermediate Frobenius identity motivated the linear combination in this paper. We prove the three-term relation without using that identity. We use classical recurrences and a multinomial formula of Gorodetsky \cite{gor}. Theorem~\ref{th:main} controls all the digits of the first lift. Theorem~\ref{new:fixed} separates the vertex and the displacement needed to evaluate the digit at a prescribed rational number.

\section{The common operator and the boundary terms}
In the differential identities we treat $d$ as an indeterminate. The symbol $\partial$ acts on rational functions before specialization. Set $t_b=d-b$, $\partial=\partial_d$ and
\[
 (A_b,B_b,C_b)=(10,3,9),\quad(7,2,-8),\quad(-17,-6,72).
\]
Zagier's rows C, A and F, with the sign $(-1)^n$ in F, give \cite{gor,oss}
\[
 n^2 U_{b,n}=(A_b n(n-1)+B_b)U_{b,n-1}-C_b(n-1)^2U_{b,n-2}.
\]
Take $U_{b,0}=1$ and $U_{b,-1}=0$. For the first row the transform with weight one gives $\sum_j\binom nj^2\binom{2j}j$ by Vandermonde's identity. Alternatively, all three recurrences follow from the Franel recurrence by replacing the series $f(z)$ with $f(z/(1-cz))/(1-cz)$, $c=1-b/4$. For $a_{b,n}$ the factors on the right become
\[
 2(2n-1)(A_bn(n-1)+B_b),\qquad
 -4C_b(n-1)(2n-1)(2n-3),
\]
and the one on the left becomes $n^3$.

\begin{lem}\label{lem:edge}
For $b\in\mathcal B$, $a_{b,p}\equiv2B_b\bmod p^2$.
\end{lem}
\begin{proof}
By Vandermonde's identity $\binom{2p}p\equiv2\bmod p^2$. In A and C we obtain $U_{b,p}\equiv B_b$ from the expressions involving powers of binomial coefficients, since only the endpoints remain. For F we use formula (1.8) of \cite{gor}. Each summand contains five multinomial coefficients with row sums $p$. In each of the three column sums the first four rows have weight one and the last has weight two. All three sums equal $2p$. A row with more than one nonzero entry contributes a factor $p$. There cannot be exactly one such row, since the column sums modulo $p$ would force every entry of that row to be a multiple of $p$. Only the vertices remain. Dividing their indices by $p$ gives those for $n=1$, with the same signs since $p$ is odd.
\end{proof}

The natural object to differentiate is $Y_b=t_b^{-1/2}F_b$. We treat the roots formally, using the branch with leading term $d^{-1/2}$ at infinity. For the corresponding infinite series the three $Y_b^\infty$ agree formally at infinity. Indeed, the linear functional $\mathcal A(X^j)=U_{0,j}$ gives $U_{b,n}=\mathcal A((X-b/4)^n)$, so $Y_b^\infty=\mathcal A((d-4X)^{-1/2})$, expanded in $1/d$. Their common operator is
\begin{equation}\label{eq:op}
 \mathcal L=\Delta\partial^3+\tfrac32\Delta'\partial^2+
 (13d/4-42)\partial+\tfrac18 .
\end{equation}
To check this, in the coordinate $t_b$ we have $\Delta=t_b^3-4A_bt_b^2+16C_bt_b$. Applying \eqref{eq:op} to the powers $t_b^{-n-1/2}$ reproduces the preceding recurrence. After truncation only the indices $p,p+1$ remain. The first contributes, up to sign, $p^3a_{b,p}$. The second contains $p\,a_{b,p-1}$ and $p\mid\binom{2p-2}{p-1}$. Hence $\mathcal L Y_b\equiv0\bmod p^2$.

\section{Cancellation among the three branches}
We use $h=(p-1)/2$, $s_b=d^p-b$ and the normalized functions
\[
 H_b=t_b^h F_b,\qquad Q_b=\sqrt{s_b}\,Y_b
 =H_b\left(1+\frac{s_b-t_b^p}{t_b^p}\right)^{1/2}.
\]
The last expression defines the branch by the binomial series in the $p$-adic completion of $\mathbb Z_p[d,1/\Delta]$. This is valid since $s_b-t_b^p$ is a multiple of $p$ as a polynomial. In particular, at fixed precision the calculations involve rational functions. Modulo $p$,
\[
 Q_b\equiv H_b\equiv\mathcal H(d):=\mathcal A((d-4X)^h).
\]
Indeed the terms $n>h$ disappear and $\binom hn\equiv\binom{-1/2}n$. At an admissible argument $T_b\equiv(\frac dp)\mathcal H(d)\bmod p$.

\begin{lem}\label{lem:W}
In the preceding ring, $W=\sum_b\lambda_b s_b Q_b\equiv0\bmod p^2$.
\end{lem}
\begin{proof}
First, $s_bQ_b\equiv[t_b^p+\frac32(s_b-t_b^p)]H_b\bmod p^2$. The negative powers in $H_b$ have coefficients divisible by $p$ and pole order at most $h$. Thus $W$ is a polynomial modulo $p^2$.

Second, $\mathcal L W\equiv0\bmod p^2$. Indeed, apply the Leibniz rule to $s_b^{3/2}Y_b$. Terms in which the factor is undifferentiated vanish by \S{}2. Every positive-order derivative of $s_b$ contributes a factor $p$. Hence, for $1\le j\le 3$,
\[
 \partial^j(s_b^{3/2})\equiv\tfrac32\sqrt{s_b}\,\partial^j(d^p)
 \pmod{p^2},\qquad
 \sqrt{s_b}\,\partial^kY_b\equiv\partial^k\mathcal H\pmod p.
\]
The remaining terms cancel because $\sum_b\lambda_b=0$.

Third, we compute the degree at infinity. The infinite series contribute $Y^\infty\sum_b\lambda_b(d^p-b)^{3/2}$. The first two terms vanish by $\sum_b\lambda_b=\sum_b b\lambda_b=0$, leaving only negative powers. After removing the tails, the degree is at most $h$ and the coefficient of $d^h$ is $-\sum_b\lambda_b a_{b,p}$, which vanishes modulo $p^2$ by Lemma~\ref{lem:edge}, since $B_b=3-b/4$.

Finally, $\mathcal L(d^j)$ has degree at most $j$ and the coefficient of $d^j$ is $(j+1/2)^3$, a unit for $0\le j<h$. Descending through the coefficients gives $W=0$ modulo $p^2$.
\end{proof}
The cancellation occurs before we choose a rational point. This form of the identity allows us to study an entire class of lifts at once.

\section{The lifting law}
Fix an admissible class. Choose $\epsilon=(\frac dp)$, $\tau=d-d^p$ and $S=\sum_b\lambda_b Q_b$. By \S{}3, $S$ is divisible by $p$ in the completed ring. In this class $\tau\in p\Zp$ and
\[
 T_b=\epsilon\,Q_b(1+\tau/s_b)^{1/2},
\]
since the sign of the root is determined by $t_b^h$ modulo $p$. Expanding through degree two gives
\begin{align}
 \epsilon\mathcal C(d)&\equiv W+\tfrac32\tau S+
 \tfrac38\tau^2\mathcal H(d)J(d)\pmod{p^3},\label{eq:expand}\\
 J(d)&=\sum_b\frac{\lambda_b}{d-b}=\frac{1152}{\Delta(d)}.\notag
\end{align}
This already proves divisibility by $p^2$. Within the class, $W/p^2$ and $S/p$ are constant modulo $p$ by the integrality established in \S{}3, and $\tau(d+pv)\equiv\tau(d)+pv\bmod p^2$. Thus the coefficient of $v^2$ in \eqref{eq:lift} is $3HJ/8$. The coefficient of $v$ is
\[
 \epsilon\left(\frac{3S}{2p}+\frac{3\tau}{4p}\mathcal H J\right)
 \equiv \frac{3}{2p}\sum_b\lambda_b T_b
 \equiv\frac{432k}{d-36}\pmod p,
\]
where the last reduction eliminates $T_{36}-T_0$ by the relation just proved. These expansions hold coefficientwise in $v$.

\section{When the quadratic term vanishes}
For $Y=Y_b$ define the differential quadratic form
\[
 I(Y)=\Delta(2YY''-Y'^2)+\Delta'YY'+(d/4-2)Y^2 .
\]
We have $I'=2Y\mathcal L Y\equiv0\bmod p^2$. In $t_b$, $I$ contains only exponents between $-2p$ and $0$. It therefore suffices to check $0,-p,-2p$. The infinite solution has $I=0$ in characteristic zero, since it is constant and the leading term $t_b^{-1/2}$ gives zero. Truncation leaves the constant term unchanged. At $t_b^{-p}$ only the cross term between $t_b^{-1/2}$ and $a_{b,p}t_b^{-p-1/2}$ is missing, with factor $2p^2$ by direct substitution. The lowest term contains $a_{b,p-1}^2$. Thus $I(Y_b)\equiv0\bmod p^2$.

If $H=0$, this identity first forces $Y_b'=0\bmod p$. Moreover, $Y_b''\ne0\bmod p$. Indeed, $\mathcal H$ satisfies $\mathcal L\mathcal H=0\bmod p$, obtained by differentiating $t_b^{p/2}Y_b$, and has degree $h<p$. A zero of order $m\ge3$ outside $\Delta=0$ would give the nonzero factor $m(m-1)(m-2)$ in the lowest-degree term of the equation. Now $I(Y_b)\equiv2\Delta Y_bY_b''\bmod p^2$, whence $T_b\equiv0\bmod p^2$. This completes the proof of Theorem~\ref{th:main}.

\section{A criterion in terms of common moments}
Let $d_0$ be the integer representative between $0$ and $p-1$ of the residue class of an admissible rational number $d$. Write $v=(d-d_0)/p\bmod p$. To apply \eqref{eq:lift} we compute its three coefficients at $d_0$. We show how to obtain the constant term without knowing the three series to precision $p^3$.

With $t_b=d_0-b$ define $M_j=\mathcal A((d_0-4X)^j)$, $h=(p-1)/2$ and
\[
 c=\frac{2\binom{2p}{p}}{4^p},\quad e_j=(-1)^j\binom{p-1}j,\quad
 R_j=\sum_b\lambda_b\left(\frac{d_0t_b}p\right)t_b^{1-j}.
\]
Then $p\mid R_h$ by Euler's criterion and $\sum_b\lambda_b t_b=0$. The constant term is given by
\begin{equation}\label{eq:mom}
 \frac{\mathcal C(d_0)}{p^2}\equiv
 \frac{c}{p}\left(e_h M_h\frac{R_h}p+
 \sum_{\substack{0\le j<p\\j\ne h}}\frac{e_j M_j R_j}{2j+1}\right)\pmod p.
\end{equation}
We compute the expression in parentheses modulo $p^2$, with $R_h$ modulo $p^3$. We need all the moments only modulo $p^2$. The final division is exact in $\Zp$ by Theorem~\ref{th:main}.

\begin{proof}
For $F_b$ apply $\mathcal A$ to the sum through $p-1$ of $\binom{-1/2}n ((d_0-4X)/t_b-1)^n$. The coefficient of $z^j$ in $\sum_{n<p}\binom{-1/2}n(z-1)^n$ is
\[
 \binom{-1/2}j(-1)^{p-1-j}\binom{-3/2-j}{p-1-j}
 =\frac{cp\,e_j}{2j+1}.
\]
Multiplication by the three weights and separation of $j=h$ give the formula.
\end{proof}

To compute $M_n$ take $M_0=1$, set terms with negative indices equal to zero and use
\[
\begin{split}
 n^2 M_n={}&[(3d_0-40)n(n-1)+d_0-12]M_{n-1}\\
 &-\Delta'(d_0)(n-1)^2 M_{n-2}
 +\Delta(d_0)(n-1)(n-2)M_{n-3}.
\end{split}
\]
This follows by expanding $y(x)=\mathcal A((x-4X)^{-1})$ in $x-d_0$. The equation $(\Delta y')'+(x-12)y=0$ is equivalent to the recurrence for $U_{0,n}$, and the coefficient of $(x-d_0)^{-n-1}$ in $y$ is $(-1)^nM_n$. The proof also works for any rational center.

\markbox{If $H\ne0$, the discriminant of the polynomial in \eqref{eq:lift} determines whether there are zero, one or two admissible digits. By Hensel's lemma each simple root lifts uniquely to an exact zero of $\mathcal C(d+pv)/p^2$ in $\Zp$. If $H=0$, either every digit works for the third power or none does. The case of a double root of the reduction is resolved to arbitrary precision in \cite{PG06}.}

\section{Two orbital parameters and five exceptions}
To relate the calculation to \cite{PG01} we fix the branch corresponding to one third of the period in Reissner--Nordström spacetime. In the notation $s=Q^2/(4M^2)$, $w=4M^2/b_{\rm imp}^2$, set $s=q-q^2/2$, $w=1/(2q^2)$, $1+1/\sqrt2\le q\le2$. Passing to the model with a marked flex gives
\[
 W^2=(1-2Z)^2-2Z^3/q.
\]
The point $(0,1)$ in this affine chart is a flex, since the line $W=1-2Z$ meets the cubic with multiplicity three. Taking the point at infinity as the identity, $(0,1)$ has order three. Choosing a point $(t,0)$ imposes $q=2t^3/(1-2t)^2$. With $u=(8t-3)/9$ we obtain the level-six parameter $d=(1-9u^2)^2/[u(1-u)(1-9u)]$. To check the identification, in the Tate form $Y^2+(1-c)XY-\beta Y=X^3-\beta X^2$ take $c=(2t-1)/(3-2t)$, $\beta=c(1+c)$, $X=\beta-c^2 Z/t$ and $2Y+(1-c)X-\beta=\beta cW$. Substitution gives the stated equation and $c=(9u-1)/(9-9u)$ reproduces the $j$-map of \cite{local}. The curve supplies the specialization. The subsequent arithmetic uses only $d$.

At $t=1,9/8$ we obtain $d=-16/5,-81/10$, respectively. In both cases the characters of $T_b$ are positive, since the quotients $(d-4)/d,(d-36)/d$ are rational squares. Writing $F_b=F_b(d)$, the quantities under consideration are
\[
 C_1=32F_0-81F_4+49F_{36},\qquad
 C_2=72F_0-121F_4+49F_{36}.
\]
In the first case $\mathcal C=(-4/5)C_1$ for $p>7$, in the second $\mathcal C=(-9/10)C_2$ for $p>11$. We seek $p^3\mid C_i$, interpreted in $\Zp$.

\begin{center}\small
\begin{tabular}{crrrrrrr}
\toprule
$i$ & $p$ & $H$ & $k$ & $A$ & $B$ & $v_2$ & $C_i/p^3\bmod p$\\\midrule
1 &79&64&71&50&14&25&54\\
1 &5189&2911&4075&4571&3699&2802&5080\\
1 &6529&2500&847&2635&2791&4345&2859\\
2 &13&3&2&9&8&2&9\\
2 &1303&676&441&118&892&920&325\\
\bottomrule
\end{tabular}
\end{center}
There are no other exceptions in the intervals $7<p\le10^6$ for the first orbit and $11<p\le10^6$ for the second (\S{}19). Here $A,B$ are the quadratic and linear coefficients of \eqref{eq:lift}, centered at the original rational number. The two digits are $0$ and $v_2=-B/A$. The last column proves that the observed valuation is exactly three.

\textbf{Example.} At $p=79$ the defect is $50v^2+14v$. Changing $d$ to $d+79$ breaks divisibility by $79^3$, whereas $d+25\cdot79$ preserves it. The residue $H=64$ remains unchanged. Thus the first residue alone cannot decide whether an exception occurs.

\section{Reproducibility and limits of the evidence}
The program \texttt{cuda\_franel.py 50000 2003} runs \texttt{busqueda.cu} on an NVIDIA GeForce RTX 3050 with 6 GB of memory. We computed 10\,257 pairs consisting of a prime and a fixed specialization. To avoid division at each step, the kernel propagates $(n!)^3a_{b,n}t_b^{-n}$ and the partial sums multiplied by $(n!)^3$. It removes this factor at the end. Modular products use Montgomery reduction with 64-bit integer arithmetic and the high half of the product. The moduli are smaller than $2^{60}$.

For each prime between 5 and 2003 the second search includes all admissible classes. We evaluated the digits $v=0,1,2$ and interpolated the three columns of \eqref{eq:lift}. The program \texttt{auditar.py} checked both nonconstant coefficients against $H,k$ in all 278\,142 classes and verified the counts.
\begin{center}
\begin{tabular}{lrr}
\toprule
Residue & Admissible digits per class & Classes \\\midrule
$H\ne0$ & 0 & 134\,935\\
$H\ne0$ & 1 & 276\\
$H\ne0$ & 2 & 135\,248\\
$H=0$ & 0 & 7\,666\\
$H=0$ & $p$ & 17\\\bottomrule
\end{tabular}
\end{center}
The quadratic law gives 281\,631 successes among 362\,887\,622 possible lifts. We infer this total from the formula. On the CPU we checked 348 fixed specializations using moments, 41 directly from the definitions and the five exceptions to precision $p^4$ with the unscaled recurrence. The option \texttt{--todos} extends the moment check to the entire file.

\textbf{Scope of the counts.} The search by residue class establishes no density for a fixed $d$. We give a polynomial criterion for the identically zero classes in \S{}20.

To compute the polynomial directly at a rational center $d=N/D$, run \texttt{python criterio.py p N D}. The program applies \S{}6 at this center without first passing to the least representative. In \texttt{fijos.csv} the residue refers to $C_i$, whereas the program returns the coefficients of $\mathcal C/p^2$. The conversion factors are given in \S{}7.

\section{\texorpdfstring{The fourth power in classes with $H=0$}{The fourth power in classes with H=0}}
\begin{cor}
Suppose $H=0$ and $\mathcal C(d)\equiv0\bmod p^3$. Then for every $v\in\Zp$
\[
 \frac{\mathcal C(d+pv)}{p^3}\equiv
 \frac{\mathcal C(d)}{p^3}+\frac{\mathcal C'(d)}{p^2}v+
 \frac{432}{d-36}\frac{T_4'(d)-T_0'(d)}{p}v^2\pmod p .
\]
The derivatives treat the characters as constant in the class of $d$.
\end{cor}
\begin{proof}
At $d$ we have $Q_b\equiv0\bmod p^2$ and $Q_b'\equiv0\bmod p$ by \S{}5. The same holds at $x=d+pv$ by Taylor expansion, coefficient by coefficient. In the expansion of \S{}4 the terms with $\tau(x)^j$, $j\ge2$, vanish modulo $p^4$. Moreover, $W$ is divisible by $p^2$ and $S$ by $p$ as functions. Hence
\[
 \epsilon\mathcal C(x)\equiv W(d)+pvW'(d)+
 \tfrac32(\tau(d)+pv)(S(d)+pvS'(d))\pmod{p^4}.
\]
The linear coefficient is divisible by $p^3$, and the quadratic coefficient divided by $p^3$ is $3S'(d)/(2p)$. To eliminate $\epsilon$ we use $T_b'\equiv\epsilon Q_b'\bmod p^2$, differentiating the root in \S{}4 at $d$. Since $\sum\lambda_b T_b\equiv\mathcal C'\equiv0\bmod p^2$, we have $\sum\lambda_b(d-b)T_b'\equiv0\bmod p^2$. Eliminating $T_{36}'$ gives the result.
\end{proof}
In the 17 classes in the last row of \S{}8, $d$ is the least positive representative. We display the coefficients of $Av^2+Bv+C$ in this corollary and its roots.
\begin{center}\small
\renewcommand{\arraystretch}{1.03}
\begin{tabular}{rrrrrl}
\toprule
$p$ & $d$ & $A$ & $B$ & $C$ & $v$ modulo $p$\\\midrule
23&11&15&22&10&$\varnothing$\\
29&13&28&1&23&11, 19\\
43&9&16&33&32&$\varnothing$\\
109&43&46&68&87&19, 98\\
173&106&89&36&155&33, 91\\
277&9&210&92&67&$\varnothing$\\
277&11&220&182&64&$\varnothing$\\
463&2&197&53&333&$\varnothing$\\
509&391&152&181&232&116, 288\\
691&101&317&682&538&472, 546\\
967&358&557&928&683&9, 31\\
971&406&863&479&658&$\varnothing$\\
1093&582&148&628&177&$\varnothing$\\
1151&483&1020&591&12&$\varnothing$\\
1291&1047&1238&648&384&1154, 1221\\
1303&526&519&1203&666&130, 1246\\
1489&167&1222&737&841&227, 919\\\bottomrule
\end{tabular}
\end{center}
Nine classes have two simple roots, each with a unique lift by Hensel's lemma. The other eight have no solution modulo $p^4$. The program \texttt{cuarta.py} computes the Taylor coefficients and reevaluates the roots. The formula of \cite{PG06} quoted in \S{}20 rules out a drop in degree for all admissible primes.

\section{Prescribing exceptions while preserving the fraction of a period}
In the family of \S{}7 we have
\[
 d(t)=\frac{16t^2(3-4t)^2}{(8t-3)(3-2t)(1-2t)},\qquad
 d'(1)=-\frac{672}{25},\qquad d'(9/8)=-\frac{1386}{25}.
\]
The interval $1<t<9/8$ gives $729/400<q<2$, since $q$ is decreasing. By \cite{PG01} every rational point of the interval yields $0<s<1/4$, a rational $w$ and a fraction $H_{\rm arco}/\Omega=1/3$. Here $H_{\rm arco}$ denotes the integral along the ray.

\begin{cor}
For each subset of $\{13,79,1303,5189,6529\}$ there is a dense set of rational numbers $t$ in this interval such that, among these five primes, precisely those in the subset satisfy $p^3\mid\mathcal C_p(d(t))$. Here the subscript indicates the prime defining the truncation.
\end{cor}
\begin{proof}
Let $t_p$ be the center of \S{}7 for $p$, namely $1$ in the first example and $9/8$ in the second. Both the denominator of the map and its derivative are units at $t_p$. For each prime choose $v_p=v_2$ from the table if the prime belongs to the subset and $v_p=1$ otherwise. Impose
\[
 t\equiv t_p+p\,v_p/d'(t_p)\pmod{p^2}.
\]
Taylor expansion gives $d(t)\equiv d(t_p)+pv_p\bmod p^2$ and the law of \S{}4 gives the conclusion, since none of the second roots equals $1$. By the Chinese remainder theorem the conditions are equivalent to a single class $a$ modulo $M=\prod_p p^2$. For any positive integer $L\equiv1\bmod M$ we may take the rational numbers $(a+jM)/L$, $j\in\mathbb Z$. The step size $M/L$ tends to zero as $L$ grows, proving density.
\end{proof}

\markbox{A single orbit admits all five exceptions. For
\[
 t=\frac{19067558857260060262364819147}{18498346352034008823543786490}
\]
the residues of $\mathcal C_p(d(t))/p^3$ are $8,57,962,466,5807$ in increasing order of the five primes. All are nonzero.}

The program \texttt{orbitas.py} checks all 32 patterns by recurrence modulo $p^4$. The same argument works for any finite set of primes with admissible centers at which the derivative is a unit and with at least one favorable and one unfavorable digit. The behavior outside the chosen set is unrestricted. This construction changes the physical system as $t$ varies and preserves the fraction of the period. It does not settle the statistics for a fixed orbit.

\section{The fixed orbit and the discriminant polynomial}
From now on $x$ is an indeterminate replacing $d$. We retain $\mathcal L,\mathcal H,\Delta$ from \S\S{}2--3, $h=(p-1)/2$ and set $\eta=(\frac{-3}p)$. The boundary constant is
\[
 \kappa=-\frac{\sum_b\lambda_b a_{b,p}}{p^2}\bmod p.
\]
Division is valid by Lemma~\ref{lem:edge}. Define $P=\kappa\mathcal H+P_0$, where $\deg P_0<h$ and
\begin{equation}\label{eq:source}
 \boxed{\mathcal L P_0=-288\left[\eta x^{h-1}+(x-4)^{h-1}+
 \eta(x-36)^{h-1}\right].}
\end{equation}
The operator is triangular with diagonal $(j+1/2)^3$ invertible for $0\le j<h$. This gives $P_0$ in $h$ steps in $\Fp$ without lifting the sums.

\begin{thm}\label{new:fixed}
At an admissible point $d$ let $\epsilon=(\frac dp)$, $H=\epsilon\mathcal H(d)$, $C=\mathcal C_p(d)/p^2\bmod p$, $A=432H/\Delta(d)$ and $B=432k/(d-36)$.
\begin{enumerate}
\item If $H\ne0$, the value and discriminant of the quadratic in \S{}4 are
\begin{align}
 C &= \epsilon P(d)+\frac{108\,d(d-4)}{(d-36)H}\,k^2,\label{new:ord}\\
 B^2-4AC &= -\frac{1728\,\mathcal H(d)P(d)}{\Delta(d)}.\label{new:disc}
\end{align}
\item If $H=0$, we have $\mathcal H''(d)\ne0$ and
\begin{equation}\label{new:ss}
 C=\epsilon\left(P_0(d)+\frac{864}{\Delta(d)\mathcal H''(d)}\right).
\end{equation}
\end{enumerate}
\end{thm}
\markbox{For a fixed ordinary orbit an exception occurs precisely when
\[
 B^2=-1728\,\mathcal H(d)P(d)/\Delta(d).
\]
The right-hand side being a square only guarantees that \emph{some} digit works. On a supersingular fiber, $\kappa$ disappears and the exception is decided entirely in $\Fp$.}

The ordinary criterion uses $k$, obtainable from two series modulo $p^2$. The calculation of $\kappa$ by a harmonic sum is given at the end of \S{}14. The proof of Theorem~\ref{new:fixed} requires only its definition at the boundary. A further expression for the particular solution in terms of the solutions of the inhomogeneous equations appears in \cite[\S{}2]{PG07}.

\section{The first correction as a rational function}
We reduce in $\Fp(x)$ the functions $Z=S/p$ and $R=W/p^2$ of \S\S{}3--4. Set $t_b=x-b$, $e_b=(x^p-b-t_b^p)/p$, $J=1152/\Delta$ and
\[
 M_b=\sum_{n=h+1}^{p-1}(a_{b,n}/p)t_b^{h-n}.
\]
Let $\operatorname{pp}_b$ denote the part with strictly negative powers of $t_b$. The binomial expansions of $Q_b$ and $s_b Q_b$ give
\begin{align*}
 \operatorname{pp}_b Z
 &=\lambda_b\operatorname{pp}_b\left(M_b+\frac{e_b\mathcal H}{2t_b^p}\right),\\
 \operatorname{pp}_b R
 &=\lambda_b\operatorname{pp}_b\left(\frac32 e_bM_b+
                         \frac38\frac{e_b^2\mathcal H}{t_b^p}\right).
\end{align*}
Indeed, $H_b$ has polar part $p M_b$ before reduction and $t_b^pH_b$ is polynomial.

\begin{lem}\label{lem:z}
In $\Fp(x)$ we have
\[
 Z'-\frac{\mathcal H'}{\mathcal H}Z
   =\tfrac12 J^p\big(x^{p-1}\mathcal H-\Delta^h\big),
 \qquad Z=O(x^{h-2p})\quad(x\to\infty).
\]
\end{lem}
\begin{proof}
We apply the differential identity of \cite[\S{}4]{PG06}. Its proof is independent of the criterion in Theorem~\ref{new:fixed}. For $D_b=(H_b-H_0)/p\bmod p$ and $\ell_b=(1/t_b-1/x)/2$ it gives
\[
 D_b'-(\mathcal H'/\mathcal H)D_b=\ell_b\mathcal H-\Delta^h\ell_b^p .
\]
We sum with weights $\lambda_b$ and add the relative derivatives of $\mathcal H\sum_b\lambda_b e_b/(2t_b^p)$, since this is the difference between $Z$ and $\sum_b\lambda_bD_b$. We use $e_b'=x^{p-1}-t_b^{p-1}$. In detail, $\sum_b\lambda_b\ell_b=J/2$ and $\sum_b\lambda_b e_b'/t_b^p=x^{p-1}J^p-J$. The contribution in $J$ cancels.

At infinity the full series in $S$ give $Y^\infty\sum\lambda_b(x^p-b)^{1/2}=O(x^{h-2p})$. The tails start at $x^{h-p}$ with total coefficient $\sum\lambda_b a_{b,p}$ divisible by $p^2$. Hence $\deg_\infty Z<h-p$. If its degree $j$ were greater than $h-2p$, the leading coefficient on the left would contain the factor $j-h\ne0$ in $\Fp$, while the right-hand side would be of order $O(x^{h-2p-1})$. This is impossible.
\end{proof}

\section{The polar part is a square divided by the period}
\begin{lem}\label{lem:sq}
Let $P_*$ be the polynomial part of $R$ at infinity. We have
\[
 \boxed{R=P_*+\frac{3Z^2}{2J^p\mathcal H}.}
\]
\end{lem}
\begin{proof}
At a regular zero $r$ of $\mathcal H$, the order of $\mathcal H$ is two by \S{}5. This argument holds over the algebraic closure. The equation in Lemma~\ref{lem:z} gives $Z(r)=0$ by comparison of residues and
\[
 Z'(r)=\tfrac12 J(r)^p\Delta(r)^h
\]
by comparison of constant terms. Thus the quotient has no poles at these zeros. At $x=b$, $\mathcal H$ has order at most one. Indeed, if the order were $2\le m\le h$, the leading coefficient of $\mathcal L\mathcal H$ would contain the nonzero factor $\Delta'(b)m(m-1)(m-1/2)$.

Near $b$, $J^p=\lambda_b t_b^{-p}+O(1)$. To compute the polar part of the quotient we may replace $Z$ by $\lambda_b(M_b+e_b\mathcal H/(2t_b^p))$. The cross terms with the regular remainder are regular because $p-h-1\ge0$. Likewise, $t_b^p M_b^2/\mathcal H$ is regular by $p-2h=1$. The other terms of the square, after multiplication by $3t_b^p/(2\lambda_b\mathcal H)$, give $\lambda_b(3e_bM_b/2+3e_b^2\mathcal H/(8t_b^p))$, the second polar part of \S{}12. The correction of relative order $t_b^p$ on inverting $J^p$ produces no poles. Finally $Z^2/(J^p\mathcal H)=O(x^{h-p})$ by Lemma~\ref{lem:z}. The difference is polynomial and has polynomial part $P_*$.
\end{proof}

For $d\in\Zp$ put $\delta=(d-d^p)/p\bmod p$. The expansion in \S{}4 gives
\[
 \epsilon C=R(d)+\tfrac32\delta Z(d)+\tfrac38\delta^2 J(d)\mathcal H(d).
\]
If $\mathcal H(d)\ne0$, completing the square gives
\[
 \epsilon C=P_*(d)+\tfrac38 J(d)\mathcal H(d)
      \left(\delta+\frac{2 Z(d)}{J(d)\mathcal H(d)}\right)^2.
\]
On substituting $d+pv$, the reductions of $J,\mathcal H,Z$ remain fixed and $\delta$ changes to $\delta+v$. Hence the value at the vertex is $\epsilon P_*(d)$. If $\mathcal H(d)=0$, the value of the quotient in Lemma~\ref{lem:sq} is $3Z'(d)^2/(J(d)\mathcal H''(d))=864/(\Delta(d)\mathcal H''(d))$. It remains to identify the polynomial $P_*$.

\section{An inhomogeneous equation of low degree}
The problem of recovering an observable of a truncation from its boundary terms is studied in \cite{pfintegral}. Here the three branches allow us to carry out this reduction directly at infinity.
\begin{proof}[Completion of the proof of Theorem~\ref{new:fixed}]
Let $Y_b^{\rm cola}=\sum_{n\ge p}a_{b,n}t_b^{-n-1/2}$ and $U=\sum_b\lambda_bY_b^{\rm cola}$. By the calculation at infinity in \S{}3, the polynomial part of $W$ is that of $-x^{3p/2}U$. Indeed, the next term of the prefactor $(x^p-b)^{3/2}$ lowers the degree by at least $p$, and the contribution of the three full series has negative degree. Thus $P_*$ has degree at most $h$ and its coefficient of $x^h$ is $\kappa$.

To compute $\mathcal L P_*$ we work only in nonnegative degrees. The relevant coefficients of $x^{3p/2}U$ are divisible by $p^2$ according to Lemma~\ref{lem:W}. To make the commutation precise, set $B=x^{3p/2}U$. We obtain the conjugate operator $x^{3p/2}\mathcal L x^{-3p/2}$ by replacing $\partial$ with $\partial-3p/(2x)$. Its difference from $\mathcal L$ is a multiple of $p$ and does not increase degrees. In the nonnegative degrees of $B$ the error is therefore a multiple of $p^3$. No negative degree can rise to a nonnegative degree. Since $\mathcal L Y_b^{\rm cola}=-\mathcal L Y_b$, it suffices to take the polynomial part of $x^{3p/2}\sum_b\lambda_b\mathcal L Y_b/p^2$. By \S{}2 the index $p$ disappears. The next index contributes the coefficient
\[
 -4C_b p(2p-1)(2p+1)a_{b,p-1}/p^2
 \equiv -4C_b U_{b,p-1}\pmod p ,
\]
since $\binom{2p-2}{p-1}/p\equiv-1$. The remaining factor $x^{3p/2}t_b^{-p-3/2}$ has polynomial part $t_b^{h-1}$ modulo $p$ on expanding $(x/t_b)^{3p/2}$.

Finally $U_{4,p-1}\equiv\sum_{j=0}^{p-1}(-1)^j=1$ and $U_{0,p-1}\equiv\sum_{j=0}^h\binom{2j}j\equiv(-3)^h=\eta$. The transform of \S{}2 gives $U_{36,p-1}\equiv\sum_{j<p}U_{0,j}9^{-j}$. By the coefficient identity in \S\S{}15--16, which follows by taking a constant term without using the present theorem and also holds on the singular fiber $z=1/9$, this sum is the coefficient of $y^{p-1}$ in $(-(8y-1)(2y-1)^2/81)^h$. Since $\binom{p-1}k\equiv(-1)^k$, the coefficient is $(-4/81)^h(8/2-1)^h=\eta$. Now $\lambda_b C_b=72$ on all three branches. This proves \eqref{eq:source} and $P_*=P$. Substituting the vertex into the quadratic law gives \eqref{new:ord} and \eqref{new:disc}, and the value at the double zero gives \eqref{new:ss}.
\end{proof}

\textbf{The boundary datum.} Let $B_n(X)$ be the Bernoulli polynomial with $B_1(X)=X-1/2$ and set $L=\eta B_{p-2}(1/3)$. We use as inputs the cases with initial index one of Liu \cite[Theorem 2.2]{liu} and Mao \cite[Theorem 1.4]{mao}, respectively $U_{0,p}\equiv3+p^2L/2$ and $U_{36,p}\equiv-6-5p^2L\bmod p^3$. In the second input the convention is $Q_n=\sum_j\binom nj(-8)^{n-j}f_j=U_{36,n}$, with the opposite sign in odd degrees from that of row F with positive parameters. Since $f_p\equiv2\bmod p^3$ and $8U_{0,p}-9f_p+U_{36,p}\equiv-p^2L\bmod p^3$, we obtain
\[
 \kappa=2L=4\sum_{j=1}^{\lfloor p/3\rfloor}j^{-2}\quad\text{in }\Fp .
\]
Indeed, with $N=\lfloor p/3\rfloor$, Faulhaber's formula gives $\sum_{j=1}^Nj^{-2}\equiv B_{p-2}(N+1)/(p-2)\bmod p$. Depending on $p\equiv1,2\bmod3$, the argument reduces to $2/3,1/3$. Reflection gives $L/2$. For the sign convention see also \cite[\S{}15.1]{gessel}.

\section{A Frobenius trace on the gravitational orbit}
For the family of \S{}7 we introduce a second coordinate of level six
\[
 z=\frac{2t-1}{2t-3},\qquad L(z)=z(1-z)(1-9z),\qquad R_0=1-9z^2 .
\]
One verifies $d=R_0^2/L(z)$. The coordinate $z$ and the one in \S{}7 are distinct and related by $z=(1-9u)/(9(1-u))$. Write $E_t$ for the cubic of \S{}7 and set $a_p(E_t)=p+1-\# E_t(\Fp)$. We work at primes of good reduction, with the denominators and numerators of $t$, $2t-1$, $2t-3$, $L(z)$, $R_0$ and $\Delta(d)$ all units.
\begin{thm}\label{new:trace}
$H=a_p(E_t)^2\bmod p$. In particular $H=0$ is equivalent to supersingular reduction.
\end{thm}
\begin{proof}
Let $A(z)=\sum_{n\ge0}U_{0,n}z^n$, let $A_{<p}$ be its truncation and let $s=L/R_0^2$. The period identity of \cite{local} is
\[
 \sum_{n\ge0}\binom{2n}n U_{0,n}s^n=R_0 A(z)^2.
\]
We can check this without modular theory. The recurrence in \S{}2 gives $(LA')'+(9z-3)A=0$. With $a=L'/L$ and $b=(9z-3)/L$, the squares are annihilated by the operator $\partial_z^3+3a\partial_z^2+(a'+2a^2+4b)\partial_z+2b'+4ab$. Substituting $d=R_0^2/L$ and $Y=\sqrt L\,A^2$ in \eqref{eq:op} gives this operator multiplied by $\Delta(d)\sqrt L/(d')^3$. The normalized recurrence at infinity gives uniqueness.

Since $U_{0,n}$ is the constant term of $[(1+X+Y)(1+1/X+1/Y)]^n$, the Lucas congruence follows by separating the first digit. For the digit $j<p$ the exponents lie in $[-j,j]^2$, with the origin the only point whose two coordinates are multiples of $p$. The same property holds for the central binomial coefficients. Dividing the series by their $p$-th powers gives $F_0(d)=R_0^{1-p}A_{<p}(z)^2$ as functions modulo $p$, and the prefactor equals one at the rational point.

The same constant term extraction gives
\[
 A_{<p}(z)=[X^{p-1}Y^{p-1}]\big[XY-z(1+X+Y)(XY+X+Y)\big]^{p-1}.
\]
Substituting $Y=r-X$ preserves that coefficient with $r$ in place of $Y$. In total degree $2p-2$ the powers of $Y$ greater than $p-1$ contribute zero by Lucas's theorem.

\section{The auxiliary curve and restrictions on the primes}
For a trinomial $aX^2+bX+c$ the coefficient of $X^{p-1}$ in its power of exponent $p-1$ is $(b^2-4ac)^h$ in $\Fp$, by expanding the terms with equal numbers of factors $aX^2$ and $c$. Thus the coefficient of $(ac)^j b^{p-1-2j}$ is $\binom{p-1}{2j}\binom{2j}j\equiv(-4)^j\binom hj$. Applying this identity and reversing the polynomial in $r$ with reference degree $4h$ gives
\[
 A_{<p}(z)=[y^{p-1}]
 \big[(-z+(1-z)y)(-z+(1-5z)y-4zy^2)\big]^h.
\]
For a separable cubic this coefficient equals the trace modulo $p$, as we see by summing the quadratic character over $y\in\Fp$. Indeed, among positive exponents up to $3h$ only $p-1$ is a multiple of $p-1$, and the constant term sums to zero. After translating the root $z/(1-z)$ to the origin and dividing by the leading coefficient, the cubic becomes $u(u^2+A'u+B')$ with
\[
 A'=-\frac{1-6z-3z^2}{4z(1-z)},\qquad B'=\frac z{(1-z)^2}.
\]
In $E_t$ we use $X=(-2/q)(Z-t)$, $Y=(-2/q)W$. We obtain $Y^2=X(X^2+A_tX+B_t)$, where
\[
 A_t=4-\frac{3(2t-1)^2}{t^2},\qquad B_t=\frac{(2t-1)^3(2t-3)}{t^4}.
\]
For $u_0=2(2t-1)/t^2$ we have $A_t=u_0 A'$ and $B_t=u_0^2 B'$. Only quadratic twists occur, and these preserve the square of the trace. Since $p\ge5$, the Hasse bound implies $|a_p|<p$, and divisibility by $p$ is equivalent to vanishing of the trace. This completes the proof.
\end{proof}

\begin{cor}
If $H=0$ on the first orbit, $p\equiv11\bmod12$ and $(\frac5p)=1$. On the second orbit, vanishing of the trace requires one of the following conditions.
\[
 p\equiv23\bmod24,\qquad
 p\equiv17\bmod24,\;(\tfrac5p)=1,\qquad
 p\equiv11\bmod24,\;(\tfrac5p)=-1.
\]
\end{cor}
\begin{proof}
The flex and the point of order two in \S{}7 imply $6\mid p+1$ when the trace is zero. If $D_t=A_t^2-4B_t$ is a square there are four points of $2$-torsion. If it is a nonsquare, the unique point of order two is divisible by two precisely when $B_t$ is a square. By the duplication formula, the abscissa of a half satisfies $X^2=B_t$, and then one of $A_t\pm 2\sqrt{B_t}$ is a square since their product is $D_t$. Thus $4\mid p+1$ is equivalent to at least one of $D_t$ and $B_t$ being a square. The ordered pair of their square classes is $(5,-1)$ on the first orbit and $(6,-15)$ on the second. Quadratic reciprocity gives the list.
\end{proof}

\section{The displacement and the fixed orbit}
Suppose $H\ne0$. Just as we reconstruct $P$ by descent, we obtain $Z$ by summing its three polar parts from \S{}12, since it is strictly proper. For $x=d\bmod p$ let
\[
 \xi_p(d)=\frac{d-d^p}{p}+\frac{\Delta(x)Z(x)}{576\mathcal H(x)}
 \quad\text{in }\Fp .
\]
Comparing the linear term in \S{}13 with \S{}4 gives
\[
 \xi_p(d)=\frac{B}{2A}=\frac{d(d-4)k}{2H},\qquad
 \boxed{C=\epsilon P(x)+A\xi_p(d)^2.}
\]
The only second-digit data in this first formula come from the Fermat quotients of $d,4,36$. Indeed, for $b\ne0$ and $t=x-b$,
\[
 e_b=\frac{b^p-b}{p}+\sum_{j=1}^{p-1}\frac{(-1)^{j-1}b^{p-j}}{j}t^j
 \quad\bmod p,\qquad e_0=0 .
\]
The program \texttt{orbita\_fija.py} implements this criterion. For $n>h$ it propagates $\binom{2n}n/p$ in the residue field, removing the factor $p$ at step $n=h+1$. This version avoids evaluating all three sums modulo $p^3$.

\textbf{Interpretation via the canonical lift.} We explain what this step depends on. Let $u$ be the coordinate of \S{}7 and let $r=(1-2u+9u^2)/(1-9u^2)$, so that $r^2=(d-4)/d$. We use only the two orbits of \S{}7 in the stated intervals, with $H\ne0$. Their denominators and the factors of $r$ are units. Moreover $r(u)\bmod p\in\Fp^\times$, so $T_4=F_4$. The ordinary identity of \cite{local}, before specialization at CM points, gives
\[
 F_4(d)r(\mathfrak F(u))\equiv F_0(d)r(u)\pmod{p^2}
\]
for the quotient by the canonical subgroup. The map $\mathfrak F$ reduces to Frobenius and fixes the canonical lift $u_{\rm can}$ of the rational reduction. Its derivative vanishes modulo $p$, so $\mathfrak F(u)\equiv u_{\rm can}\bmod p^2$. From $r^2=(d-4)/d$ we deduce $\partial_d\log r=2/(d(d-4))$ in the coordinate $d$. In particular
\[
 \frac{r(u)}{r(\mathfrak F(u))}
 \equiv1+\frac{2(d-d(u_{\rm can}))}{d(d-4)}\pmod{p^2}.
\]
Substituting into the quotient $F_4/F_0$ and using $k=(F_4-F_0)/p\bmod p$ gives
\[
 \xi_p(d)=\frac{d-d(u_{\rm can})}{p}\bmod p .
\]
The distance to the canonical point and the critical value enter separately. The preceding proof of the arithmetic criterion is independent of this interpretation.

\section{A Newton polygon and a comparison with Iwasawa theory}
With the characters fixed, $G_p(X)=\mathcal C_p(d+X)$ belongs to $\Zp[[X]]$. Choosing a generator of $\mathbb Z_p$ allows us to view this ring as an Iwasawa algebra. This interpretation is purely algebraic. In \cite{iwa,cuarto,PG10} the additional arithmetic identifications arise from specific operations on towers of sums.
\begin{cor}
The series $G_p$ has $\mu=0$ and Weierstrass degree $l=2$ for $H\ne0$, and $l=4$ for $H=0$. The $l$ roots of the distinguished polynomial, counted with multiplicity, all have valuation at least $2/l$. An exception occurs precisely when at least one valuation exceeds this threshold.
\end{cor}
\begin{proof}
Reducing on the formal disk gives, with $t_b=d-b$,
\[
 G_p(X)\equiv\epsilon\mathcal H(d+X)
       \sum_b\lambda_b t_b(1+X/t_b)^{1-h}\pmod p.
\]
The second factor starts with $(432/\Delta(d))X^2$ and the first has order zero or two. This gives the two degrees. If $G_p=\sum c_jX^j$, then by \S{}4 we have $p^2\mid c_0$, $p\mid c_1$ and $c_1/p\equiv B$. In the case $l=4$, $p^2\mid c_1$ and $p\mid c_2,c_3$. For a root of valuation $0<r<2/l$ the term of degree $l$ would have strictly smaller valuation than all the others. The sum of the valuations of the roots is $v_p(c_0)$ by Weierstrass preparation, with the convention $v_p(0)=\infty$.
\end{proof}

\textbf{A counterexample in each direction.} For $p=13$ the traces in \S{}7 are $2,-4$ by direct counting. The Frobenius fields are $\mathbb Q(\sqrt{-3})$ and $\mathbb Q(i)$, both of class number one. If $\pi$ is the unit root of $T^2-a_pT+p$, Gold's criterion \cite{gold} detects the jump in the cyclotomic invariant $\lambda_p>1$ by the condition $\pi^{p-1}\equiv1\bmod p^2$. On substituting $\pi\equiv a_p-p/a_p$ this is equivalent to
\[
 a_p^2q_p(a_p)+1=0\bmod p,\qquad q_p(a)=(a^{p-1}-1)/p .
\]
The two Gold residues are $0,6$ and the Franel residues $C$ are $12,0$, respectively. For these two curves a jump for the Frobenius field is neither necessary nor sufficient. The comparison concerns the quadratic Frobenius field. The criterion does not identify the invariant of the field with that of the curve.

\section{Two fixed orbits up to one million}
For the two centers in \S{}7 we include every prime up to $10^6$ subject to the lower bounds in that section. The columns $r_i$ count ordinary primes for which exactly $i$ digits yield the congruence modulo $p^3$. The last column counts the successes for the original orbit, which corresponds to the digit zero.
\begin{center}
\begin{tabular}{crrrrrr}
\toprule
Orbit&Total&$H=0$&$r_0$&$r_1$&$r_2$&Successes\\\midrule
1&78\,494&94&39\,302&0&39\,098&3\\
2&78\,493&189&39\,329&1&38\,974&2\\\bottomrule
\end{tabular}
\end{center}
In the five exceptions of \S{}7, all ordinary, the cancellation is between nonzero terms. To show the signs we give the residues in the common normalization $\mathcal C_p$.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
Orbit&$p$&$\xi_p$&$\epsilon P$&$A\xi_p^2$&$\mathcal C_p/p^3$\\\midrule
2&13&12&4&9&1\\
1&79&27&48&31&20\\
2&1\,303&843&589&714&359\\
1&5\,189&3\,788&4\,433&756&1\,125\\
1&6\,529&1\,092&3\,900&2\,629&2\,936\\\bottomrule
\end{tabular}
\end{center}
The ordinary cases with $k=0$ occurred at $p=887$ for the first orbit and at $p=239$ and $p=313$ for the second. None was exceptional. For $p=26189$ on the second orbit, $A=845$, $B=13625$, $C=13509$ and the discriminant is zero. The double root $v=6268$ gives $\mathcal C_p(d+pv)/p^3\equiv10624\bmod p$. Replacing $v$ with $v+pu$ leaves that digit unchanged because the reduced derivative vanishes. There is no lift to $p^4$.

\textbf{Verification.} The first CUDA kernel of \S{}8 here returns the sums multiplied by $-((p-1)!)^3$, a common factor congruent to one modulo $p$ by Wilson's theorem. This preserves $H,k,C$. A second kernel computed directly the character sums of $8r^2-(1-r)^3$ and $729r^2-100(1-r)^3$, twists obtained with $r=1-2Z$. The squares agreed in all 156\,987 cases. We checked 10\,257 rows against the preceding table and 19 cases on the CPU modulo $p^4$. We also checked \eqref{new:disc} in all 278\,142 classes of \S{}8 and \eqref{new:ss} in the 7\,683 classes with $H=0$. The program of \S{}17 underwent 1\,331 direct checks.

\section{The seventeen classes and the question of infinitude}
There is a geometric criterion for the list in \S{}9. With $U=\mathcal H$ and $V=P_0$ form
\[
 \mathscr B=\Delta(UV''+VU''-U'V')+
              \tfrac12\Delta'(UV'+VU')+(x/4-2)UV .
\]
Differentiation gives $\mathscr B'=U\mathcal L V+V\mathcal L U=U\mathcal L P_0$. At a regular zero of $U$ we have $\mathscr B=\Delta U''P_0$. By \eqref{new:ss}, the classes in which all digits work are precisely the roots outside $\Delta=0$ of
\[
 \gcd\left(x^p-x,\ \mathcal H,\ \mathscr B+864\right).
\]
Of the seventeen, only $(p,d)=(23,11),(29,13),(509,391),(1151,483)$ pass the test of the two positive characters in \S{}7. The main theorem of \cite{PG06} proves that if $H=0$ and $C=0$, the quadratic coefficient in \S{}9 is always $864(\frac{(d-4)(d-36)}p)/\Delta(d)\ne0$. Thus at most two digits give the fourth power.

\textbf{What is known to be infinite.} The $j$-invariants of the curves in \S{}7 are $16384/5$ and $57960603/31250$, both nonintegral rational numbers. In particular, the curves do not have complex multiplication. By Elkies \cite{elk,dist} there are infinitely many primes with $H=0$ for each orbit. We even have $\sum_{H=0}1/p<\infty$ by partial summation and Serre's bound as reviewed in \cite{dist}, $O_E(X/(\log X)^{3/2-\varepsilon})$ with $0<\varepsilon<1/2$. Vanishing of $\mathscr B+864$ at the same point is an additional condition.

\textbf{What remains open.} For ordinary primes let $R_p=\{v\in\Fp:Av^2=-\epsilon P(d)\}$, $r_p=\#R_p$ and $e_p(x)=\exp(2\pi ix/p)$. We restrict both sums to admissible ordinary primes. By orthogonality the number of ordinary exceptions up to $X$ is exactly
\[
 \underbrace{\sum_{p\le X}\frac{r_p}{p}}_{M(X)}
 +\sum_{p\le X}\frac1p\sum_{j=1}^{p-1}e_p(j\xi_p(d))
                            \sum_{v\in R_p}e_p(-jv).
\]
It would suffice to prove $M(X)\to\infty$ and a bound of $o(M(X))$ for the second sum. Up to one million, $M$ is approximately $1.713$ and $1.520$. This is an average over digits. Proving cancellation on the scale of a single residue with $d$ fixed remains open. Neither equidistribution on fixed intervals nor towers for a single prime \cite{fractal,iwa} justify this step.

\section{Dependencies and reproducibility}
The proof in \S\S{}11--14 uses \cite[\S{}4]{PG06} in Lemma~\ref{lem:z}. In the reverse direction only the calculations in \S\S{}2--5 enter. The discriminant criterion requires neither the canonical lift in \S{}17 nor the harmonic evaluation of the boundary term. The coefficient extraction of \cite{PG07} and the comparison at the cusp in \cite{PG09} give complementary descriptions of the particular solution. The displacement is still needed when an ordinary point is specified.

In the revision directory, \texttt{python orbita\_fija.py 79 -16 5} runs the criterion. \texttt{python criterio\_pf.py} reproduces the polynomial search from the initial table. \texttt{python validar.py} checks both tables up to one million. Regenerate the data with \texttt{ampliar.py} and \texttt{trazas.py} in that order. The numerical checks complement the proofs. 

{\small
\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25934990}{10.5281/zenodo.25934990}. The archive README lists the scripts and gives the commands for reproducing the checks.

}
\end{document}